\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,.7}
\definecolor{darkred}{rgb}{.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,
 urlcolor=darkblue,pdfauthor={Igor Pak},pdftitle={Prescribed values of three counting functions}}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}

\def\.{\hskip.06cm\relax}
\def\ts{\hskip.03cm\relax}
\def\nin{\noindent}

\def\Z{\mathbb Z}
\newtheorem{thm}{Theorem}[section]

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\def\red{\operatorname{red}}
\def\SYT{\operatorname{SYT}}

\def\cR{\mathcal R}
\def\cT{\mathcal T}
\def\cQ{\mathcal Q}

\def\cL{\mathcal L}
\def\D{\Delta}
\title[Prescribed values of three counting functions]
{Prescribed values of three counting functions\\ in algebraic combinatorics}
\author{Igor Pak}
\date{}
\begin{document}
\begin{abstract}
For almost every positive integer \ts $k$, the smallest permutation with
\ts $k$ \ts reduced words has \ts $k+1$ \ts letters, and the smallest skew shape with
\ts $k$ \ts standard Young tableaux has \ts $k$ \ts boxes.  For each problem the number
of exceptions up to \ts $K$ \ts is \. $(3+2\sqrt2)\sqrt K+O(K^{1/3})$.
Every \ts $k\ge3$ \ts is a Littlewood--Richardson coefficient with outer shape
a staircase of \. $O(\log k\,\log\log k)$ \. rows.  Under Zaremba's
conjecture \ts $O(\log k)$ \ts rows suffice.  We also give a deterministic
polynomial-time construction for unrestricted outer shapes.
These results resolve three problems of Chan and Pak.
\end{abstract}
\maketitle

\section{Introduction}
How large an object do we need to realize a prescribed count?
We consider three counts arising from diagrams in algebraic
combinatorics.  Every positive integer occurs in each case.
For two of the counts even a modest saving over the elementary
linear bound is impossible for almost every integer.  For the third,
a polylogarithmic bound holds for every integer.

Chan and Pak~\cite{CP24a} call a counting function \defn{concise} if every
value \ts $k\ge 2$ \ts in its range occurs on an input of size at most
\. $C(\log k)^c$, for fixed \ts $C,c>0$.
We measure permutations by their number of letters, skew shapes by
their number of boxes, and Littlewood--Richardson coefficients by
the number of boxes in the outer partition.

\smallskip

\subsection{Reduced words and skew tableaux}
For \ts $w\in S_n$, let \ts $\red(w)$ \ts count its \defn{reduced words}, i.e., shortest
factorizations into adjacent transpositions.  Equivalently, it counts shortest
sequences of adjacent swaps sorting~$w$.  For a skew
shape \. $D=\lambda/\mu$, let \ts $\SYT(D)$ \ts be the number of bijective fillings
of its boxes with \. $1,\ldots,|D|$ \. increasing along rows from left to right
and down columns.  We allow disconnected shapes.  For \ts $k\ge 2$, define
\[
 r(k)\,:=\,\min\{n:\,\red(w)=k,\ w\in S_n\},\qquad
 t(k)\,:=\,\min\{|D|:\,\SYT(D)=k\}.
\]
The permutation \. $(k+1,2,1,3,\ldots,k)$ \. has \ts $k$ \ts reduced words.  Indeed,
in sorting it, the swap of \ts $2$ \ts and \ts $1$ \ts may occur in any of the \ts $k+1$ \ts
gaps between or around the \ts $k$ \ts moves of the largest letter, except when
that letter separates them.  The skew shape \ts $(k,1)/(1)$ \ts consists of a row
of length \ts $k-1$ \ts and an isolated box.  Thus \. $r(k)\le k+1$ \. and \ts $t(k)\le k$.

\smallskip
\begin{thm}\label{t:main}
Let \ts $\cR$ \ts and \ts $\cT$ \ts be the sets of integers \ts $k\ge 2$ \ts for which \ts $r(k)<k+1$ \ts
and \ts $t(k)<k$, respectively.  For either \. $\mathcal E=\cR$ \. or \. $\mathcal E=\cT$,
we have
\[
 \bigl|\mathcal E\cap[1,K]\bigr|
 \.=\.(3+2\sqrt2)\sqrt K\,+\,O(K^{1/3}).
\]
\end{thm}
\smallskip

\begin{cor}\label{c:main}
Neither \ts $\red$ \ts nor \ts $\SYT$ \ts is concise.  In particular,
Conjecture~{\rm 6.6} in~\cite{CP24a} is false, and the answer to
Question~{\rm 5.24} there is negative.
\end{cor}
\smallskip

\subsection{Littlewood--Richardson coefficients}
For partitions \. $\lambda,\mu,\nu$ \. with \. $|\lambda|=|\mu|+|\nu|$,
let \. $c^\lambda_{\mu\nu}$ \. be the coefficient of the Schur function
\ts $s_\lambda$ \ts in \. $s_\mu s_\nu$, equivalently the coefficient of
\ts $s_\nu$ \ts in \. $s_{\lambda/\mu}$ \. when \. $\mu\subseteq\lambda$.
The familiar identity
\[
 c^{(3r,2r,r)}_{(2r,r),(2r,r)}\.=\.r+1
\]
gives a linear bound~\cite[Example~5.3]{CP24a}.
Let \. $\delta_m=(m,m-1,\ldots,1)$ \. be the \defn{staircase} with \ts $m$ \ts rows, and let
\[
 \cL_m\,:=\,\bigl\{c^{\delta_m}_{\mu\nu}:\,\mu,\nu\subseteq\delta_m,\
                 |\mu|+|\nu|=|\delta_m|\bigr\}.
\]

\smallskip
\begin{thm}\label{t:stairs}
There is an absolute constant \ts $c>0$ \ts such that, for all sufficiently large~$m$,
\[
 \bigl\{1,2,\ldots,\lfloor\exp(c\.m/\log m)\rfloor\bigr\}
 \.\subseteq\.\cL_m.
\]
Under Zaremba's conjecture there is an absolute constant \ts $c'>0$ \ts
such that, for all sufficiently large \ts $m$,
\[
 \{1,\ldots,\lfloor\exp(c'm)\rfloor\}\.\subseteq\.\cL_m.
\]
\end{thm}
\smallskip

\begin{cor}\label{c:stairs}
Littlewood--Richardson coefficients are concise, proving
Conjecture~{\rm 6.7} in~\cite{CP24a}.  Unconditionally, every \ts $k\ge3$ \ts
occurs with a staircase of \. $O((\log k\,\log\log k)^2)$ \. boxes.
Under Zaremba's conjecture, \. $O((\log k)^2)$ \. boxes suffice for every
\ts $k\ge2$.  Unconditionally, for almost every \ts $k$ \ts the minimum number
of boxes is of order \ts $(\log k)^2$, both for staircases and for
unrestricted outer shapes.
\end{cor}
\smallskip

Our first construction uses a carefully chosen numerator for a
given denominator.  A second construction uses only the binary
digits of \ts $k$ \ts and gives an efficient algorithm.

\smallskip
\begin{thm}\label{t:det}
Given \ts $k\ge2$ \ts in binary, one can construct in deterministic polynomial
time partitions \. $\lambda,\mu,\nu$ \. with \. $c^\lambda_{\mu\nu}=k$ \. and
\. $|\lambda|=O((\log k)^3)$.
\end{thm}
\smallskip

\subsection{Related work}
For straight shapes the hook-length formula~\cite{FRT54} implies that
\. $f^\lambda:=\SYT(\lambda)$ \. divides \ts $|\lambda|!$.  Thus a prime value~$p$ \ts
requires at least \ts $p$ \ts boxes~\cite[Prop.~5.25]{CP24a}.  This divisibility fails
for skew shapes.  For example, \ts $(3,2)/(1)$ \ts has four boxes and five tableaux.

Stanley~\cite{Sta84} introduced the symmetric functions that connect
reduced words to tableaux.  Billey, Jockusch and Stanley~\cite{BJS93}
identified the skew tableau case with \ts $321$-avoiding permutations.
Tenner~\cite{Ten17} proved that \ts $\red$ \ts is monotone under pattern containment.
Chan and Pak~\cite[$\S$6.11]{CP24a} used the correspondence for
\ts $321$-avoiding permutations to relate their two problems.
We keep track of the longest row or column under this correspondence.
Using the dimension bounds for diagram Specht modules in~\cite{BP14},
we show that a permutation with at most \ts $K$ \ts reduced words can be
reduced to one with \ts $O(\log K)$ \ts inversions by deleting one letter.
Counting the possible diagrams then leads to a short list of
quadratic sequences accounting for the main term in Theorem~\ref{t:main}.

Pak, Panova and Yeliussizov~\cite{PPY19} proved exponential growth
of the largest Littlewood--Richardson coefficient in the number of boxes.  This leaves open which
intermediate values occur.
Chan and Pak~\cite[Sec.~6.12]{CP24a} observed that their conjecture would
follow from the analogous conjecture for contingency tables.  We proceed
directly from the Littlewood--Richardson rule~\cite{LR34}.
In Section~4 we take \. $\lambda=\mu+\nu-e_1+e_m$, where \ts $e_i$ \ts denotes
the \ts $i$-th unit vector.  Thus the corresponding tensor product component
is obtained by subtracting the highest root in type~$A$.
For these triples, Besson, Jeralds and Kiers~\cite[Cor.~1]{BJK22}
give a lower bound of two for the multiplicity.

We compute the multiplicity by counting binary strings with prescribed
weak inequalities between neighbors.  Equivalently, we count order ideals
of an oriented path.  The connection with continued fractions appears
in Morier-Genoud and Ovsienko~\cite[Thm.~4]{MO20}, who give a \ts $q$-analogue.
Kravitz--Sah~\cite{KS21} and Chan--Pak~\cite{CP24b}
used continued fractions to prescribe the number of linear extensions
of posets of width two.  Here the binary strings record membership
in an order ideal.  A standard tableau, in contrast, records a
linear extension of the order on boxes generated by the row and
column inequalities.

Finally, counting reduced words is \. $\#\mathrm P$-complete even
for \ts $4321$-avoiding permutations~\cite{Pak26}.  Computing
Littlewood--Richardson coefficients with unary inputs is also
\. $\#\mathrm P$-complete~\cite{Pan26,LM26}.  These Turing reductions
need not preserve individual values.  The opposite answers to the
two conciseness questions illustrate the distinction.

\medskip

\section{How many small values occur?}

\subsection{Permutation diagrams}
The \defn{Rothe diagram} of \ts $w\in S_n$ \ts is
\[
 D(w)\,:=\,\{(i,w(j)):\,i<j,\ w(i)>w(j)\}.
\]
Thus each inversion gives one box.  In a diagram \ts $D$, write \ts $a(D)$ \ts for
the largest number of boxes in any row or column, and let \ts $\rho$ \ts and
\ts $\gamma$ \ts be the partitions obtained by sorting its positive row and column
lengths, respectively.  For \ts $D=D(w)$ \ts we have
\begin{equation}\label{e:specht}
 \red(w)\.=\.\dim S^D\.\ge\.\max\{f^\rho,f^\gamma\},
\end{equation}
where \ts $S^D$ \ts is the generalized Specht module.  Its dimension is unchanged
by permuting rows and columns independently or deleting empty ones.
Indeed, the Stanley symmetric function is the Frobenius characteristic
of \ts $S^D$, and the coefficient of \. $x_1\cdots x_{|D|}$ \. is both \ts $\dim S^D$ \ts and \ts $\red(w)$.
The constituents indexed by \ts $\rho$ \ts and the conjugate of \ts $\gamma$ \ts both
occur, and transposition preserves the number of standard tableaux.
See~\cite[Def.~2.7, Thm.~2.9 and Lemma~3.11]{BP14}.

\smallskip
\begin{lem}\label{l:count}
Uniformly for \ts $A\ge 1$, the number of distinct values \. $\red(w)\le K$ \.
with \. $a(D(w))\le A$, over permutations of arbitrary size, is at most
\[
 (A+1)\,\exp\!\left(O\left(\frac{\log K\,\log\log\log K}
                                      {\log\log K}\right)\right)
 \.=\.(A+1)\,K^{o(1)}.
\]
\end{lem}
\smallskip
\begin{proof}
Assume \. $2\le\red(w)\le K$.  Let \. $L=\lceil\log_2 K\rceil$,
\ts $a=\rho_1$ \ts and \ts $b=\gamma_1$.  We may assume \ts $a\ge b$, since
inversion of \ts $w$ \ts transposes the diagram and preserves the count.
We first find a set \ts $E$ \ts of \. $m=O(L/\log L)$ \. entries meeting every inversion.
Order the entries by simultaneous increase of position and value.  Make a
linear extension by removing two minimal elements whenever possible,
listing the larger value first.  Otherwise remove the unique minimum.
The entries removed singly form a chain, since each precedes all entries
then remaining.

Suppose there were \ts $d$ \ts pairs.  We can reach this linear extension from
\ts $w$ \ts by adjacent swaps removing inversions.  Indeed, move each successive
entry left to its prescribed place.  Every entry it passes was originally
to its left and must be larger, by the definition of the order.
The \ts $d$ \ts pairs are now disjoint adjacent inversions.  Swap them in any
order and finish sorting.  This gives \ts $d!$ \ts distinct shortest sorting
sequences, so \ts $d!\le K$.  The \ts $m=2d$ \ts paired entries give the desired set~$E$.

\smallskip
We next show that deleting one entry leaves \ts $O(L)$ \ts inversions.
For any nonempty partition \ts $\nu$, filling the antidiagonals in order
of increasing \ts $i+j$, in arbitrary order within each, gives
\[
 f^\nu\.\ge\.2^{|\nu|-\nu_1-\ell(\nu)+1}.
\]
Indeed, there are at most \. $\nu_1+\ell(\nu)-1$ \. antidiagonals, and one of
size \ts $h$ \ts contributes \. $h!\ge 2^{h-1}$ \. choices.
Here \ts $\ell(\nu)$ \ts denotes the number of parts.  Since the longest column
meets \ts $b$ \ts rows, \. $\ell(\rho)\ge b$.  Thus filling the first row and column of \ts $\rho$ \ts first
gives
\[
 K\.\ge\. f^\rho \.\ge\. \binom{a+b-2}{b-1}\.\ge\.2^{b-1}.
\]
By~\eqref{e:specht} and the antidiagonal bound,
\[
 \sum_{i\ge2}(\rho_i-1)\.\le\.L,\qquad
 \sum_{j\ge1}(\gamma_j-1)\.\le\.L+b-1\.\le\.2L,
\]
where both sums run over positive parts.  Delete the entry \ts $v$ \ts corresponding
to a row of length~$a$.  Every surviving inversion meets \. $E\setminus\{v\}$ \.
in its first or second entry.  The corresponding rows and columns have
total length at most \ts $2m+3L$, as claimed.

\smallskip
Finally, discard all entries now in no inversion and replace the remaining
values by their ranks.  The resulting permutation has at most \ts $2(2m+3L)$ \ts
letters.  To specify it, choose the positions and ranks of the \ts $j\le m$ \ts
remaining entries of~$E$.  The others are increasing.  The relative order
of the \ts $j$ \ts chosen entries is determined by their Lehmer code, which records
for each entry the number of smaller chosen entries to its right.  The sum of
the code is at most \ts $2m+3L$.  For a fixed length and \ts $j$, there are at most
\[
 \binom{2(2m+3L)}{j}^{\!2}\binom{2m+3L+j}{j}
 \.\le\.\exp\!\left(O\left(\frac{L\log\log L}{\log L}\right)\right)
\]
choices, by stars and bars and the bound \. $\binom{n}{j}\le(en/j)^j$ \. for
\ts $j>0$.  Recording the length, \ts $j$, and the position and rank of \ts $v$ \ts relative to
the retained entries costs only a polynomial factor in~$L$.

Of the discarded entries, those in no inversion of~$w$ \ts are irrelevant.
The others form inversions only with~$v$.  They all lie on the same side
of~$v$, since two on opposite sides would form an inversion with each other.
Up to row and column permutations, they therefore add singleton columns
in the row of~$v$, or singleton rows in its column.  It suffices to
specify the side and their number, at most \ts $A$.  The diagram invariance
in~Section~2.1 completes the proof.
\end{proof}

\smallskip

\subsection{From tableaux to reduced words}
For clarity, we describe the correspondence of~\cite{BJS93} in the
direction needed here.  After deleting empty rows and columns, write
the nonempty skew shape as \. $D=\lambda/\mu$ \. with \ts $r$ \ts rows and \ts $s$ \ts columns.  Shuffle
\. $R_r,\ldots,R_1$ \. with \. $C_1,\ldots,C_s$ \. in two ways.  Place \ts $R_i$ \ts after
exactly \ts $\mu_i$ \ts column letters in the first shuffle and \ts $\lambda_i$ \ts in
the second.  Label the letters in the order of the second shuffle.
The first then gives a permutation \. $w\in S_{r+s}$, with \. $r+s\le 2|D|$.

The inversions are precisely the pairs \ts $(R_i,C_j)$ \ts with \ts $(i,j)\in D$.
Thus \ts $D(w)$ \ts agrees with \ts $D$ \ts up to row and column permutations and empty
lines.  In any shortest sorting sequence these pairs cross from left to right
in each row and from top to bottom in each column.  Conversely, when the next box of a
standard tableau is reached, the two letters are adjacent.  Any intervening
column letter would give an earlier box in its row, and any intervening row
letter an earlier box in its column.  Thus \. $\SYT(D)=\red(w)=\dim S^D$ \.
by~\eqref{e:specht}.  In particular, any two skew shapes or Rothe diagrams
that agree up to row and column permutations have the same count.

Lemma~\ref{l:count} now applies to \ts $\SYT$ \ts as well.
Taking \ts $A=N$ \ts gives at most \. $(N+1)K^{o(1)}$ \. distinct values up to~$K$ \ts
on inputs of size at most~$N$ \ts for either function.  This already proves
Corollary~\ref{c:main}.

\medskip

\section{The exceptional values}

\subsection{One long row}
Let \ts $D$ \ts be a Rothe diagram or a skew shape with count \ts $k$.
Write \ts $a=a(D)$ \ts and \ts $d=|D|$.  Transpose if necessary so that \ts $\rho_1=a$.
For \ts $j=2,3,4$, if \ts $d\ge a+j$ \ts and \ts $a\ge j$, then
\begin{equation}\label{e:tail}
 k\.\ge\. f^\rho\.\ge\.\binom{a}{j}.
\end{equation}
Indeed, the sorted row shape contains a subshape \ts $(a,\nu)$ \ts with \ts $|\nu|=j$.
Fill the first \ts $j$ \ts boxes of the top row first.  Interleave the remaining
\ts $a-j$ \ts boxes in that row with a fixed standard filling of~$\nu$, then
complete the tableau in any fixed admissible order.

If \ts $d\ge a+4$ \ts and \ts $k\le K$, then~\eqref{e:tail} gives \. $a=O(K^{1/4})$.  Lemma~\ref{l:count}
gives at most \. $K^{1/4+o(1)}$ \. values.  If \ts $d=a+3$, then \. $a=O(K^{1/3})$.
For each \ts $a$ \ts there are only boundedly many diagrams up to equivalence,
since the three extra boxes occupy at most three rows and three columns,
and we need only record which of these columns meet the long row.
Thus \ts $d\ge a+3$ \ts contributes \ts $O(K^{1/3})$ \ts values altogether.

If \ts $d=a$, the count is one.  For \ts $d=a+1$, the extra box gives \ts $k=a$ \ts
if its column meets the long row and \ts $k=a+1$ \ts otherwise, by the shapes
\ts $(a,1)$ \ts and \. $(a+1,1)/(1)$.  In either case \ts $d\ge k$.  Also \ts $n\ge a+1$ \ts
for a permutation in \ts $S_n$.  If \ts $a=n-1$, its first letter is \ts $n$, so
every nonempty column meets the first row.  Hence \ts $n\ge k+1$ \ts in both
cases.  Thus no such diagram witnesses an exception.

\smallskip

\subsection{Two extra boxes}
Write \. $T_j=j(j+1)/2$ \. and \ts $P_j=j(j+1)$.  Suppose \ts $d=a+2$.  We may take \ts $a\ge3$, ignoring finitely many values.
The table lists all possibilities up to independent row and column
permutations.  In the second column, \ts $b$ \ts counts the distinct columns of
the extra boxes that meet the long row.  The third column describes a
skew representative by its row intervals, from top to bottom.

\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{lccl}
\hline
Extra boxes & \ts $b$ \ts & Row intervals & Count\\
\hline
Same row &0& \. $[3,a+2],\ [1,2]$ \. & \ts $T_{a+1}$\\
         &1& \. $[2,a+1],\ [1,2]$ \. & \ts $T_{a+1}-1$\\
         &2& \. $[1,a],\ [1,2]$ \. & \ts $T_a-1$\\
\hline
Same column &0& \. $[2,a+1],\ [1,1],\ [1,1]$ \. & \ts $T_{a+1}$\\
            &1& \. $[1,a],\ [1,1],\ [1,1]$ \. & \ts $T_a$\\
\hline
Distinct rows and columns &0& \. $[3,a+2],\ [2,2],\ [1,1]$ \. & \ts $P_{a+1}$\\
 &1& \. $[2,a+1],\ [2,2],\ [1,1]$ \. & \ts $(a+1)^2-1$\\
 &2& \. $[a,a],\ [1,a],\ [1,1]$ \. & \ts $P_a-1$\\
\hline
\end{tabular}
\end{center}
\smallskip

For two boxes in one row, there are \ts $T_{a+1}$ \ts shuffles with the long
row.  One overlap forbids just the shuffle starting with both extra
boxes.  Two overlaps give the straight shape \ts $(a,2)$, with \ts $T_a-1$ \ts
tableaux by the hook-length formula.  The same-column cases count
shuffles of two chains, with the first box of the long row forced to come
first when \ts $b=1$.

In the last three cases, before imposing column comparisons,
the extra boxes can be ordered either way.
Each overlap forbids \ts $a+2$ \ts of the \ts $P_{a+1}$ \ts orders.  When \ts $b=2$, just
one order violates both conditions (the bottom box first and the top box last), giving
\. $P_{a+1}-2(a+2)+1=P_a-1$.

\smallskip

\subsection{Proof of Theorem~\ref{t:main}}
Let \ts $\cQ$ \ts be the union of the five sequences
\[
 T_j,\qquad T_j-1,\qquad P_j,\qquad P_j-1,\qquad j^2-1,\qquad j\ge 2.
\]
Every sufficiently large term \ts $k$ \ts occurs in the table with \. $a=O(\sqrt k)$,
so it is exceptional for both functions by the construction in~Section~2.2.
Conversely, outside \ts $\cQ$ \ts there are at most \ts $O(K^{1/3})$ \ts exceptional
values up to~$K$, by~Section~3.1.

The two triangular sequences contribute \. $\sqrt{2K}+O(1)$ \. terms each,
and the other three contribute \. $\sqrt K+O(1)$ \. each.  Within either group
the sequences are eventually disjoint by interlacing.  Any coincidence
between the groups gives \ts $x^2-2y^2=c$ \ts for a nonzero integer~$c$ \ts depending only on the two sequences,
by completing squares, with \. $x,y=O(\sqrt K)$ \. positive.
For \ts $Y\le y<2Y$, the fractions \ts $x/y$ \ts are distinct since \ts $c\ne0$.
They lie within \ts $O(Y^{-2})$ \ts of \ts $\sqrt2$ \ts and are separated by at least
\ts $1/(4Y^2)$.  Thus there are \ts $O(1)$ \ts solutions in each such interval
and \ts $O(\log K)$ \ts in all.  This proves the theorem.\hfill$\square$

\medskip

\section{The tableau construction}

For a reduced fraction \. $a/k=[0;a_1,\ldots,a_\ell]$ \. with \ts $0<a<k$ \ts and
\ts $a_\ell\ge2$, let \. $s(a/k):=a_1+\cdots+a_\ell$.

\smallskip
\begin{lem}\label{l:key}
We have \ts $k\in\cL_m$ \ts for every \. $m\ge s(a/k)+1$.
\end{lem}
\smallskip

In particular, the estimate \. $\min_{\gcd(a,k)=1}s(a/k)=O(\log k)$ \.
would give \. $\{1,\ldots,\lfloor e^{cm}\rfloor\}\subseteq\cL_m$ \.
for some \ts $c>0$ \ts and all large~$m$.  The unconditional bound in Theorem~\ref{t:stairs} requires only Lemma~\ref{l:arith} below.

\begin{proof}
First, \. $\cL_m\subseteq\cL_{m+1}$, since adjoining an identical first
row of length \ts $m+1$ \ts to \ts $\delta_m$ \ts and \ts $\mu$ \ts leaves the skew shape
unchanged up to translation.  We describe the construction for \ts $m\ge3$.

\smallskip
\nin\emph{The partitions.}
Write \. $\D\mu_i=\mu_i-\mu_{i+1}$, and similarly for~$\nu$.
Starting with \. $\mu_m=\nu_m=0$, choose
\[
 (\D\mu_i,\D\nu_i)\.=\.
 \begin{cases}
 (1,1) & \text{if }\ i\in\{1,m-1\},\\
 (1,0)\ \text{or}\ (0,1) & \text{if }\ 2\le i\le m-2.
 \end{cases}
\]
Then \. $\delta_m=\mu+\nu-e_1+e_m$.
The rows of \. $\delta_m/\mu$ \. have lengths
\. $\nu_1-1,\nu_2,\ldots,\nu_{m-1},1$.

\smallskip
\nin\emph{The missing letter.}
By the Littlewood--Richardson rule, we count fillings of \. $\delta_m/\mu$ \.
with \ts $\nu_i$ \ts copies of~$i$, weakly increasing along rows and strictly
increasing down columns.  Read the rows from right to left, starting at the top.
Every prefix must contain at least as many \ts $i$'s as \ts $(i+1)$'s, for every~$i$.

This last condition implies by induction that entries in row~$i$ \ts are at
most~$i$.  The first \ts $i<m$ \ts rows have \. $\nu_1+\cdots+\nu_i-1$ \. boxes.
Thus exactly one copy of one letter in \. $\{1,\ldots,i\}$ \. is still missing.
The first row consists of ones.  In row~$i$, for \. $2\le i\le m-1$,
there are just two possibilities.
\[
\begin{array}{ll}
 b_i=0:& \text{Fill the row with \ts $i$'s, leaving the same letter missing.}\\
 b_i=1:& \text{Write the missing letter on the left, then \ts $\nu_i-1$ \ts
 copies of \ts $i$.}
\end{array}
\]
In the second case the new missing letter is~$i$.  The last row contains
the one remaining letter.

\smallskip
\nin\emph{The inequalities.}
Let \. $2\le i\le m-2$.  When \ts $\D\mu_i=0$, the leftmost boxes in rows
\ts $i$ \ts and \ts $i+1$ \ts align.  If \ts $b_{i+1}=1$, the lower entry is~$i$ \ts when
\ts $b_i=1$, and is smaller than~$i$ \ts when \ts $b_i=0$.  Thus column strictness
requires exactly \. $b_i\ge b_{i+1}$.  When \ts $\D\mu_i=1$, the leftmost box
in row \ts $i+1$ \ts has no box above it.  All other column comparisons are automatic.

Just after reading the \ts $(i+1)$'s in row \ts $i+1$, the prefix condition is
\[
 \nu_i-b_i\.\ge\.\nu_{i+1}-b_{i+1}.
\]
Restoring a missing letter \ts $h>1$ \ts is always legal since all copies of
\ts $h-1$ \ts have already appeared.  Hence we need \. $b_i\le b_{i+1}$ \. when
\ts $\D\nu_i=0$, with no restriction otherwise.  Both endpoint gaps are
strict in both partitions, so the first and last rows give no further
conditions.

\smallskip
\nin\emph{The count.}
Let \ts $x,y$ \ts count admissible prefixes ending in \ts $0,1$, respectively.
Starting with \ts $(1,1)$ \ts for \ts $b_2$, each of the \ts $m-3$ \ts interior choices gives
\[
 \begin{array}{lll}
 (\D\mu_i,\D\nu_i)=(1,0) &\Longrightarrow\ b_i\le b_{i+1}
       &\Longrightarrow\ (x,y)\mapsto(x,x+y),\\
 (\D\mu_i,\D\nu_i)=(0,1) &\Longrightarrow\ b_i\ge b_{i+1}
       &\Longrightarrow\ (x,y)\mapsto(x+y,y).
 \end{array}
\]
The coefficient is the final sum \ts $x+y$.

The subtractive Euclidean algorithm takes \ts $s(a/k)$ \ts subtractions to
reduce \ts $(a,k)$ \ts to a pair with one zero, since the successive runs of
subtractions have lengths \. $a_1,\ldots,a_\ell$.  Its first step gives
\ts $(a,k-a)$ \ts and its last step starts at \ts $(1,1)$.  Reverse the intervening
\ts $s(a/k)-2$ \ts steps.  Taking \ts $m=s(a/k)+1$ \ts gives exactly the required
number of choices and the final sum~$k$.
\end{proof}

\smallskip
\nin\emph{Example.}
For \. $8/13=[0;1,1,1,1,2]$, the four steps
\[
 (1,1)\.\to\.(1,2)\.\to\.(3,2)\.\to\.(3,5)\.\to\.(8,5)
 \qquad\text{give}\qquad c^{\delta_7}_{(4,3,2,2,1,1),\,(4,3,3,2,2,1)}=13.
\]

\medskip

\section{The size bound}

\subsection{A continued fraction estimate}
For prime denominators \ts $p$, Korobov~\cite{Kor60} obtained a bound of order
\ts $\log p$ \ts on the largest partial quotient.  For the sum of partial quotients and arbitrary denominators,
see Larcher~\cite{Lar86} and Rukavishnikova~\cite{Ruk11}.
Aistleitner, Borda and Hauke~\cite[Cor.~2]{ABH24} give the bound
\. $(12/\pi^2)\log k\.\log\log k+O(\log k)$.  For completeness, we give
a short elementary argument sufficient for our purposes.

\smallskip
\begin{lem}\label{l:arith}
For \ts $k\ge3$ \ts some reduced fraction \ts $0<a/k<1$ \ts satisfies
\. $s(a/k)=O(\log k\.\log\log k)$.
\end{lem}
\smallskip
\begin{proof}
Choose \ts $a$ \ts uniformly among the units modulo~$k$.  Let \ts $N_t$ \ts be the
number of partial quotients of \ts $a/k$ \ts at least~$t$.  For each such
quotient, the preceding convergent \ts $p/q$ \ts satisfies
\[
 0<r:=|aq-kp|\.\le\.k/(tq).
\]
Indeed, writing the remaining continued fraction as \ts $z\ge t$, we have
\. $a/k=(pz+p')/(qz+q')$, where \ts $p'/q'$ \ts is the previous convergent,
with \ts $1/0$ \ts preceding \ts $0/1$.  Now use \. $|pq'-p'q|=1$.

Write \. $u=\min(q,r)$, \. $v=\max(q,r)$.  Thus \. $u\le\sqrt k$ \. and
\. $v\le k/(tu)$.  Either \. $v\equiv\pm au\pmod k$ \. or
\. $v\equiv\pm a^{-1}u\pmod k$.  Each choice of order and sign determines
\ts $p$ \ts once \ts $u,v,a$ \ts are fixed.  For fixed \ts $u$, let \. $d=\gcd(u,k)$ \. and
\ts $h=k/d$.  Each residue is uniform on \. $d\cdot(\Z/h\Z)^\times$ \. modulo~$k$,
since reduction of units modulo \ts $h$ \ts is surjective.
By inclusion-exclusion, the expected number of corresponding \. $v\le k/(tu)$ \. is
\[
 \frac{1}{\varphi(h)}
 \#\{1\le j\le h/(tu):\,\gcd(j,h)=1\}
 \.=\.\frac1{tu}+O\left(\frac{\tau(h)}{\varphi(h)}\right),
\]
where \ts $\tau$ \ts counts divisors and \ts $\varphi$ \ts is Euler's totient function.
Since \. $\tau(h),h/\varphi(h)\le k^{o(1)}$ \. and
\. $\sum_{u\le\sqrt k}\gcd(u,k)\le\sqrt k\,\tau(k)$, we obtain
\[
 \mathbb E N_t\.\ll\.\frac{\log k}{t}+k^{-1/2+o(1)}.
\]
Take \. $M=\lceil(\log k)^2\rceil$.  Then \. $\Pr(N_M>0)=o(1)$, while
\. $\mathbb E\sum_{t=1}^M N_t=O(\log k\.\log\log k)$.  On \ts $N_M=0$ \ts this
sum equals \ts $s(a/k)$, so the conditional mean gives the claim.
\end{proof}

\smallskip

\subsection{Proof of Theorem~\ref{t:stairs} and Corollary~\ref{c:stairs}}
By Lemmas~\ref{l:key} and~\ref{l:arith}, every \ts $k\ge3$ \ts occurs for all \. $m\ge C\log k\.\log\log k$ \.
for some absolute \ts $C$.  This proves the theorem for \ts $c$ \ts small enough,
since \ts $1\in\cL_1$ \ts and \ts $2\in\cL_3$.  The size bound follows from
\. $|\delta_m|=\binom{m+1}{2}$.

Zaremba's conjecture~\cite[p.~76]{Zar72} asserts that for every
\ts $k\ge2$ \ts one can choose a reduced fraction \ts $0<a/k<1$ \ts with all
partial quotients bounded by an absolute constant.  Since the
denominators of the convergents grow at least as fast as the
Fibonacci numbers, there are \ts $O(\log k)$ \ts partial quotients.
Under this conjecture, Lemma~\ref{l:key} therefore gives every
\ts $k\ge2$ \ts for all \. $m\ge C'\log k$, proving the second inclusion
and the conditional bound on the number of boxes.

By Bourgain and Kontorovich~\cite{BK14}, for almost every \ts $k$ \ts one can
choose \ts $a/k$ \ts with bounded partial quotients.  Thus again \. $s(a/k)=O(\log k)$.
On the other hand, there are at most \. $\exp(O(\sqrt N))$ \. triples of
partitions of size at most~$N$, by the classical partition bound.
Taking \. $N=\varepsilon(\log K)^2$ \. with \. $\varepsilon>0$ \. sufficiently
small gives only \ts $o(K)$ \ts values up to~$K$.  This proves the corollary.
\hfill$\square$

\medskip

\section{A deterministic construction}

\subsection{Coincidence of coefficients}
Consider the problem of deciding whether two Littlewood--Richardson
coefficients given in unary are equal.  By Theorem~\ref{t:det}, this problem
lies outside the polynomial hierarchy unless the hierarchy collapses.
Indeed, let \ts $g(k)$ \ts be the output triple, with fixed examples for \ts $0,1$.
On the image of \ts $g$, a triple has value \ts $k$ \ts exactly when it equals \ts $g(k)$.
Thus recognizability and the claim follow from~\cite[Def.~5.32 and Prop.~5.33]{CP24a}
and unary \. $\#\mathrm P$-completeness~\cite{Pan26,LM26}.

\smallskip

\subsection{Proof of Theorem~\ref{t:det}}
Write \ts $s_\alpha$ \ts for a Schur function and \. $E_i=s_{(1^i)}$.
Take integers \ts $H\ge3$, \ts $b\ge1$, and let \. $I\subseteq\{2,\ldots,H-1\}$ \.
with \ts $|I|\le b$.  Define
\[
 \nu=(b+H-2,H-1,\ldots,2,1,1),\qquad
 F=E_1^{\,b-|I|}\.\prod_{i\in I}s_{(2,1^{i-1})}
                   \prod_{\substack{2\le i\le H\\ i\notin I}}E_i.
\]
We claim that the coefficient of \ts $s_\nu$ \ts in this product is
\begin{equation}\label{e:bin}
 [s_\nu]F\.=\.b\,2^{H-2}\.-\.\sum_{i\in I}2^{H-1-i}.
\end{equation}

\smallskip
\nin\emph{Counting vertical strips.}
For \. $I=\varnothing$, Pieri's rule~\cite[Ch.~7]{Sta99}
counts chains from \. $\varnothing$ \. to \ts $\nu$ \ts adding \ts $b$ \ts single boxes,
then vertical strips of sizes \ts $2,\ldots,H$ \ts (at most one box per row).
Using the top \ts $j$ \ts rows for every strip of size \ts $j$ \ts gives \ts $\nu$ \ts with
one box moved from the last row to the first.  Thus the first \ts $t$ \ts rows
must lose exactly one box from this maximum, for each \. $1\le t\le H$.

Taking \ts $t=j$ \ts shows that a strip of size \ts $j$ \ts either uses rows \ts $1,\ldots,j$ \ts
or replaces one row \ts $q\le j$ \ts by \ts $r>j$.  This change accounts for the loss
at \ts $q\le t<r$.  The intervals \ts $[q,r-1]$ \ts partition \ts $[1,H]$ \ts in order,
since each contains its strip size.  In particular, at most one single
box goes below row~$1$, necessarily to row~$2$.  Inductively, before a
strip of size \ts $j\ge2$ \ts there are at most \ts $j$ \ts rows, so \ts $r=j+1$.

For the single boxes we have \ts $b$ \ts choices, since any one except the first
may go to row \ts $2$, or all may go to row \ts $1$.
For each \ts $2\le j<H$ \ts either choice is possible, while the last strip must
skip a row to account for \ts $t=H$.  Indeed, let \ts $q$ \ts be the first index not yet covered.  Relative
to always using the top rows, one box has moved from row \ts $1$ \ts to row \ts $q$ \ts
(with no change for \ts $q=1$).  Skipping row \ts $q$ \ts and using row \ts $j+1$ \ts
moves this box to the new bottom row and again gives a partition.
This gives \ts $b\,2^{H-2}$ \ts chains.

\smallskip
\nin\emph{The binary digits.}
Expand \. $s_{(2,1^{i-1})}=E_1E_i-E_{i+1}$ \. by Pieri.
Two negative choices leave too few boxes in the first row.
One negative choice at \ts $i$ \ts replaces \ts $E_1E_i$ \ts by \ts $E_{i+1}$, accounting
for the loss at \. $1\le t\le i$.  Take the new strip just before the original strip of size \ts $i+1$.
All earlier strips must use the top rows, since any change would
cause a second loss at the strip size.  The new strip must use rows
\. $1,\ldots,i$ \. for the same reason.  Its last box must go in row
\ts $i+1$, since there were at most \ts $i-1$ \ts rows before this strip.
Thus the first uncovered index is \ts $i+1$.  The remaining strips have sizes
\. $i+1,\ldots,H$, giving \ts $2^{H-1-i}$ \ts choices as above.  This proves~\eqref{e:bin}.

Choose \ts $\ell$ \ts maximal with \. $\ell\,2^\ell\le k$, and set
\ts $H=\ell+2$, \. $b=\lceil k/2^\ell\rceil$.  Then \. $\ell\le b\le2(\ell+1)$.
Since \. $0\le b\,2^\ell-k<2^\ell$, its binary expansion gives a set \ts $I$ \ts
with \. $b\,2^\ell-k=\sum_{i\in I}2^{H-1-i}$ \. and \. $|I|\le\ell\le b$.
Finally, arrange the diagrams of the factors of \ts $F$ \ts from northeast to
southwest in disjoint rows and columns, with no empty lines.
The resulting \. $\lambda/\mu$ \. has \. $s_{\lambda/\mu}=F$ \. by independence
of the semistandard fillings.  Its width is \ts $O(\ell)$ \ts and height \ts $O(\ell^2)$,
giving \. $c^\lambda_{\mu\nu}=k$ \. and \. $|\lambda|=O(\ell^3)$.
All choices can be made deterministically in time polynomial in
the bit length of \ts $k$, taking the factors in increasing order of
their strip sizes.\hfill$\square$

\smallskip
\nin\emph{Remark.}  We also checked~\eqref{e:bin} by an explicit
computation using the Littlewood--Richardson rule for all \ts $127$ \ts
admissible triples \ts $(H,b,I)$ \ts with \ts $3\le H\le6$ \ts and \ts $1\le b\le5$.

\smallskip

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to several
prompts.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}
\end{document}